\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\cart}{\mathbin{\square}}
\newcommand{\tauone}{\tau_1}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\title{Edge geodesic transversals in cylinders and tori:\\corrected bounds and tight multiple covers}
\author{Zackary Loevseth}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
For a finite graph, let an $r$-cover be a set of edges meeting each maximal geodesic in at least $r$ distinct edges. We show that a lower-bound lemma for the single-cover number in the recent preprint of Prabha, Sandhiya and Manuel fails, already on $C_4\cart C_5$. The unrestricted cylinder formula in that preprint also fails. We give a replacement formula for all cylinders $P_m\cart C_s$ with $m\geq2$ and $s\geq3$, namely $\min(s,2m)$ when $s$ is even and $\min(s,3m,2m+4)$ when $s$ is odd. We explicitly credit previously available cylinder subcases and counterexamples. The preprint's two-dimensional torus formula remains valid, and we supply a proof independent of the failed lemma. Finally, we characterize the edge sets attaining the incidence lower bound for multiple covers of arbitrary finite products of cycles. In particular $C_4\cart C_5$ has exactly two minimum single covers of size ten and two minimum double covers of size twenty; one double cover splits into two single covers and the other does not. The general arguments are elementary and do not depend on integer-programming output.
\end{abstract}

\section{Setup and the statements under examination}
All graphs are finite, simple and undirected. A geodesic is a shortest path, maximal if it is not a proper contiguous subpath of any longer geodesic. We regard a path and its reversal as the same object. For a positive integer $r$, write $\tau_r(G)$ for the minimum cardinality of an edge set $S$ with $|S\cap E(P)|\geq r$ for every maximal geodesic $P$ of $G$, when such a set exists. In particular $\tau_1$ is the edge geodesic transversal number $\mathrm{gt}_e$ of \cite{edge,cylinder}. We write $P_m$ for the path on $m$ vertices and $C_s$ for the cycle on $s$ vertices.

The version examined here is arXiv:2612.28229v1, dated 17 December 2026 \cite{cylinder}. Its Lemma 4.1 (p.~4) gives an additive lower bound over edge-disjoint induced subgraphs under the condition that an ambient maximal geodesic cannot contain two of their maximal geodesics as subpaths. Theorem 5.1 (p.~5) asserts $\tauone(P_m\cart C_s)=s$, and Observation 5.2 (p.~6) asserts the existence of $s$ pairwise edge-disjoint maximal geodesics in that cylinder. Neither statement restricts the aspect ratio. Theorem 6.5 (pp.~8--9) states a weaker minimum of two bounds for a torus, but its proof invokes Lemma 4.1 to claim each bound separately. The formula stated in Theorem 6.6 is valid.

There is substantial known overlap. The earlier paper \cite{edge} treats the corresponding edge-geodesic parameter, packing bounds and stacked prisms. The public formalization notes \cite{formal}, Section 3 of the notes, already point out the stacked-prism failure at $P_2\cart C_6$ and give the even-cylinder formula $\min(s,2m)$, the odd two-layer answer, the packing threshold and associated subcases. We include these facts for completeness, not as new discoveries. The proofs below address the additive lemma, the full odd-cylinder expression including its additional $2m+4$ bound, the replacement proof of the torus formula, and the tight multiple-cover classification.

\begin{lemma}[Projection]\label{lem:projection}
A path in a Cartesian product of connected graphs is a geodesic exactly when its factor projections, after suppressing stationary steps, are geodesics. A geodesic is maximal exactly when every factor projection is maximal.
\end{lemma}
\begin{proof}
Product distances add, as do the lengths of factor projections. Thus shortestness is equivalent to shortestness in each projection. If a factor projection can be extended by a step at either end to a geodesic, the corresponding product step extends the original path at the same end. Conversely, a proper extension as a contiguous subpath of a geodesic would admit a one-edge extension, whose step changes a single factor and therefore extends that factor projection.
\end{proof}
In a cycle $C_s$ the maximal geodesics are consecutive arcs of length $\floor{s/2}$, traversed in either direction. A maximal geodesic of $P_m$ is its whole path. Write
\[
 \alpha(s)=\tauone(C_s)=\begin{cases}2,&s\ \text{even},\\3,&s\ \text{odd}.\end{cases}
\]
These cycle values, also stated in \cite{edge,cylinder}, follow by marking two opposite edges in an even cycle or three edges leaving gaps of length less than $\floor{s/2}$ in an odd cycle. One edge is insufficient for an even cycle. In an odd cycle two marks leave a clean arc of length at least $\floor{s/2}$.

\section{Counterexamples to the additive lower bound}
\begin{proposition}\label{prop:counter}
The lower bound of Lemma 4.1 in \cite{cylinder} does not hold under its stated hypotheses. Its overestimate can be arbitrarily large as a ratio to the true optimum.
\end{proposition}
\begin{proof}
In $T=C_4\cart C_5$ use the four induced $C_5$ fibres at fixed first coordinate. These have disjoint vertex sets and disjoint edge sets. Each has edge geodesic transversal number three. By Lemma~\ref{lem:projection}, an ambient maximal geodesic uses exactly two edges in its $C_5$ projection, so it cannot have two distinct maximal fibre geodesics as contiguous subpaths. Thus the lemma would give $\tauone(T)\geq12$.

For the upper bound ten, use every edge from $(i,j)$ to $(i+1,j)$ for $i=0,2$ and $j\in\mathbb{Z}/5\mathbb{Z}$, with first coordinates modulo four. Each ambient maximal path has two consecutive projected $C_4$ edges, one on an even edge-index layer $i\in\{0,2\}$ and one on an odd edge-index layer $i\in\{1,3\}$, regardless of the direction of traversal. The ten chosen edges meet all such paths. For the matching lower bound, the ten paths starting at $(i,j)$ for $i=0,2$ and arbitrary $j$, taking alternately a positive $C_4$ step, a positive $C_5$ step, a positive $C_4$ step and a positive $C_5$ step, partition the forty edges of $T$. They are maximal, so at least ten edges are necessary. This gives $\tauone(T)=10<12$.

For the unbounded ratio, take $P_m\cart K_2$ with $m\geq2$ and its $m$ induced rungs as subgraphs. An ambient maximal geodesic takes one rung step and all $m-1$ path steps. Thus the hypotheses hold, and the proposed bound is $m$. Two corresponding rail edges across any fixed seam meet every maximal geodesic. Two edge-disjoint maximal paths, each using a different rail and then a rung at opposite ends, prove $\tauone(P_m\cart K_2)=2$. This known ladder value (see \cite[Corollary 2]{edge}) gives the ratio $m/2$.
\end{proof}
The underlying distinction is that hitting extensions of a fibre's maximal geodesics does not require hitting those fibre geodesics themselves. In the torus example, the intermediate inequality $\tauone(C_4\cart C_5)\geq4\tauone(C_5)=12$ in the proof of Theorem 6.5 is therefore false; the minimum asserted by that theorem is not refuted.

\section{A two-row lemma for odd cycles}
The following lemma will serve both the cylinder and torus lower bounds.
\begin{lemma}\label{lem:rows}
Let $s=2L+1\geq3$. Rows $X$ and $Y$ are copies of $C_s$ with matching vertex labels. Mark exactly two cycle edges in $X$ and at most three in $Y$. Call a column $c$ usable if an oriented arc of $L$ cycle edges can be formed from an unmarked prefix in $X$ ending at $c$ and an unmarked suffix in $Y$ beginning there. Empty prefixes or suffixes are allowed. At least $L+1$ columns are usable. The set of usable columns is unchanged on exchanging the rows.
\end{lemma}
\begin{proof}
The two marks in $X$ leave paths (including possible isolated vertices). Relabel so the larger component has vertices $0,\ldots,L+t$ and the smaller $L+t+1,\ldots,2L$, where $0\leq t\leq L-1$. If every column of the larger component is usable, the result follows.

Otherwise let $c$ be an unusable column on the larger component. Every column in $0,\ldots,t$ or $L,\ldots,L+t$ is usable by ending a full $L$-edge arc in $X$, so $t<c<L$. The $X$ prefix from $0$ to $c$ must encounter a mark on its forward continuation in $Y$ from $c$ to $L$, since otherwise $c$ is usable. Similarly, using the backward prefix from $L+t$ to $c$ requires a mark between $t$ and $c$ in $Y$. These two edge intervals are disjoint. At most one $Y$ mark remains outside the forward interval from $t$ to $L$.

For any column $w$ on the smaller component, one possible arc starts at $L+t+1$ in $X$, moves forward to $w$, and finishes in $Y$ at $t$ around the cycle. Another starts at $2L$ in $X$, moves backward to $w$, and finishes in $Y$ at $L$. Both arcs have length $L$. Their $Y$ suffixes are disjoint and outside the interval from $t$ to $L$. At least one avoids the remaining mark. All $L-t$ columns of the smaller component and the $2(t+1)$ previously identified columns are usable. Their number is $L+t+2\geq L+1$.

Exchanging $X,Y$ and reversing the arc proves the last assertion.
\end{proof}

\section{Corrected cylinder formula}
\begin{theorem}\label{thm:cylinder}
For $m\geq2$ and $s\geq3$,
\[
\tauone(P_m\cart C_s)=
\begin{cases}
\min(s,2m),&s\text{ even},\\
\min(s,3m,2m+4),&s\text{ odd}.
\end{cases}
\]
\end{theorem}
\begin{proof}
Call copies of $C_s$ rows and copies of $P_m$ columns. By Lemma~\ref{lem:projection}, orient any maximal geodesic from the first row to the last: it takes $m-1$ path steps and $L=\floor{s/2}$ cycle steps in one orientation, in some interleaving.

\emph{Upper bounds.} All $s$ edges across a fixed seam form a cover. Lifting a minimum edge geodesic cover of $C_s$ to each row gives size $m\alpha(s)$. If $s=2L+1\geq5$, partition the column labels into $U=\{0,\ldots,L\}$ and $W=\{L+1,\ldots,2L\}$. In every row mark the two cycle edges between $U$ and $W$. In the first row additionally mark $0$--$1$ and $(L-1)$--$L$, and mark the two path-direction edges across the first seam at columns $0,L$. There are $2m+4$ marks. An avoiding maximal geodesic cannot start at $0$ or $L$ in the first row because all incident edges there are marked. Its cycle moves cannot cross between $U$ and $W$. The component on $W$ has only $L-1$ cycle edges. The component on $U$ has $L$ edges, but an $L$-step oriented arc confined to $U$ must start at $0$ or $L$. Both cases are impossible. When $s=3$ the seam bound alone is sufficient.

\emph{Lower bounds.} For a cover $S$, let $x$ be its number of path-direction edges and $H$ its total number of cycle-direction edges. Consider any row. Test the maximal geodesics which travel straight down a column to that row, take a full oriented cycle arc there, then travel straight down the final column to the last row.

If the chosen row has no marks, all $2s$ oriented arcs give witnesses requiring a mark among path-direction edges. A path-direction edge can hit at most two of these witnesses: it lies either before or after the row, and thus identifies an initial or final column. Hence $x\geq s$.

If the row has precisely one mark, label the remaining cycle path $0,\ldots,s-1$. The $s-L$ unmarked $L$-arcs have endpoint pairs $(i,i+L)$ for $0\leq i<s-L$. There are $s$ oriented witnesses when $s=2L$, with distinct initial endpoints and distinct final endpoints, so each path-direction edge hits at most one. When $s=2L+1$ there are $s+1$ oriented witnesses; the only repeated initial or final column is $L$. Among selected path-direction edges at column $L$ before the row, at most two witnesses are hit in total; the same is true after the row. All other path-direction edges hit at most one each. Consequently at most $x+2$ of these $s+1$ witnesses are hit, giving $x\geq s-1$. Since $H\geq1$, in both parities $x+H\geq s$.

It remains to consider at least two marks in every row, so $H\geq2m$. This proves the even case. Suppose the odd case admits a cover with
\[
 x+H<\min(s,3m,2m+4).
\]
There is a row with exactly two marks, since otherwise $H\geq3m$. It contains a clean arc of $L$ edges: deletion of the two marked cycle edges leaves a component with at least $L+1$ vertices. Its two orientations give witnesses with disjoint path-direction edge sets, so $x\geq2$. The bound $x+H<2m+4$ now gives $H\leq2m+1$. The two end rows have exactly two marks each or one has two marks and the other three. By Lemma~\ref{lem:rows}, applied in the appropriate orientation, at least $L+1$ columns are usable between them. In each usable column the path-direction segment from the first row to the last must meet a mark, since a clean column would join the two clean arc pieces into an avoiding maximal geodesic. Therefore
\[
 x+H\geq L+1+2m.
\]
If $m\leq L+1$ this is at least $3m$, and otherwise it exceeds $s=2L+1$. Either conclusion contradicts the supposition.
\end{proof}

In particular the known example $P_2\cart C_6$ has value four, contradicting Theorem 5.1 of \cite{cylinder}; four edges cannot hit six edge-disjoint maximal paths, so Observation 5.2 also fails. The additional odd term matters for $P_5\cart C_{15}$, where the value is fourteen rather than fifteen. The even formula, the two-layer odd formula, and the earlier unrestricted counterexamples are credited to \cite{formal}; the full odd formula here is proved directly.

\section{An independent proof of the torus formula}
\begin{theorem}\label{thm:torus}
For all $a,b\geq3$,
\[
 \tauone(C_a\cart C_b)=\min\{b\alpha(a),a\alpha(b)\}.
\]
This is the value already stated in Theorem 6.6 of \cite{cylinder}.
\end{theorem}
\begin{proof}
Lifting cycle transversals in either factor gives the upper bound. Suppose a smaller cover exists. Call $C_a$ fibres rows and $C_b$ fibres columns, with $H$ selected row edges and $x$ selected column edges.

After possibly exchanging the axes we may assume each row has at least two selected edges. If every column has at least two, exchange axes. Otherwise take a column with at most one selected edge. From its vertex in any row, one of the two half-length column arcs starting there must be clean, since they are edge-disjoint. Each of the two half-length row arcs ending there must be hit, since either can be followed by the clean column arc to form a maximal geodesic. Those two arcs are edge-disjoint.

Thus $H\geq2b$, forcing $a$ odd by the alleged strict upper bound on cost. Write $a=2L+1$ and $K=\floor{b/2}$. In particular $H+x<3b$ and $H+x<3a$, hence $x<b$ and $x<3a-2b$. Together these imply $x<a$.

Let $T$ be the number of rows with exactly two marks and $D$ the number with at least four. Then $H\geq3b-T+D$. Among the $b$ forward directed windows of $K$ column steps, from row $j$ to $j+K$ modulo $b$, let $q$ count those starting in a two-mark row and ending in a row with at most three marks. The ending-row map is a permutation, so
\[
 q\geq T-D\geq3b-H.
\]
Within each such window, Lemma~\ref{lem:rows} supplies at least $L+1$ usable columns for the arc of the row factor. Each usable column must have a marked edge in the $K$-step column segment of this window, or the clean prefix, column segment and clean suffix form an avoiding maximal geodesic. Each selected column edge belongs to exactly $K$ forward windows in its column. Counting incidences yields
\[
 (L+1)q\leq Kx,\qquad (a+1)q\leq bx .
\]
If $b\leq a$, then $q\leq x$, but $q\geq3b-H>x$. If $b>a$, then $q\geq3b-H>x+3(b-a)$, while $x<a$ gives
\[
 q\leq\frac{bx}{a+1}\leq x+(b-a).
\]
Both cases contradict the assumed cost.
\end{proof}
This proves the claimed minimum without the false additive lemma. It does not claim the torus value itself as a new formula.

\section{Tight multiple covers of products of cycles}
Products of copies of $C_4$ are themselves hypercubes:
$(C_4)^{\cart k}\cong Q_{2k}$. In particular the single-cover bound and packing below, when all $n_i=4$, recover the even-dimensional hypercube value and packing in \cite[Corollary 1]{edge}. The frozen prior-art screen also identified a public note on constant-sum and square-comparison rigidity of minimum antipodal-geodesic blockers in cubes \cite{cuberigidity}. We make no novelty claim for the hypercube special case or that rigidity mechanism. The scope here is the general product-of-cycles classification.
\begin{lemma}[Rigidity of constant maximal-path sums]\label{lem:rigid}
Give the edges of a finite Cartesian product of connected simple graphs real weights. If every maximal geodesic has the same weight sum, then the weight of each edge depends only on its factor and projected edge. In each factor the resulting weights also have constant sums on maximal geodesics. Conversely, every such lifted factor assignment gives a constant sum in the product.
\end{lemma}
\begin{proof}
Consider a coordinate square with opposite weights $a,b$ and $c,d$ (horizontal and vertical, respectively). Both two-step paths across either diagonal are geodesics by Lemma~\ref{lem:projection}. Extend one route to a maximal geodesic, possible by finiteness. Replacing the chosen segment with the other two-step route preserves length and endpoints, hence gives another shortest path, with no repeated vertex. Maximality is determined by whether the endpoints permit a one-edge geodesic extension, so it too is preserved. Equality of the sums across the first and second diagonals gives $a+d=c+b$ and $a+c=d+b$, hence $a=b$ and $c=d$. Connectivity in the other factors propagates equality to all copies of each projected edge.

Concatenate maximal paths, one factor at a time. Holding all but one fixed shows that the remaining factor sums are constant. The converse follows from Lemma~\ref{lem:projection}.
\end{proof}
For a cycle $C_n$ of half-length $L'=\floor{n/2}$, constant sums on $L'$-edge arcs are equivalent to $f_i=f_{i+L'}$, where $f_i$ is the weight of the undirected cycle edge $\{i,i+1\}$ indexed by $i$ modulo $n$, by subtracting consecutive arc sums. For even $n=2L'$ this permits arbitrary weights on opposite pairs, and for odd $n=2L'+1$ all weights must be equal since $\gcd(n,L')=1$.

\begin{theorem}\label{thm:multi}
Let $G=\mathop{\square}_{i=1}^k C_{n_i}$ with $k\geq1$, $n_i\geq3$. Set $N=\prod_i n_i$, $L_i=\floor{n_i/2}$ and $L=\max_i L_i$. Let $p$ count factors of length $2L$ and $q$ count factors of length $2L+1$. An edge layer in factor $i$ consists of the $N/n_i$ product edges projecting to a specified undirected edge of $C_{n_i}$, with all other coordinates arbitrary and unchanged. For $1\leq r\leq\sum_i L_i$, every $r$-cover $S$ satisfies $|S|\geq rN/L$.

All covers attaining this numerical bound are precisely the following choices:
\begin{itemize}
\item choose $t$ out of the $pL$ opposite pairs of edge layers in the even, longest-half-length factors;
\item choose $u$ of the $q$ whole odd, longest-half-length directions;
\item include no other edges, and require $t+Lu=r$.
\end{itemize}
Their number is the coefficient of $z^r$ in $(1+z)^{pL}(1+z^L)^q$. If $L>1$, a tight $r$-cover admits a partition into $r$ single covers exactly when it uses no whole odd direction. If $L=1$, every tight cover admits such a partition.
\end{theorem}
\begin{proof}
Let $M$ be the number of maximal geodesics counted modulo reversal. Every maximal geodesic has exactly $L_i$ steps of direction $i$, and translations are transitive on the $N$ edges of each direction. An individual direction-$i$ edge therefore occurs in $ML_i/N$ of the paths. Writing $S_i$ for the part of $S$ in direction $i$ and summing hit inequalities gives
\[
 rM\leq\sum_i |S_i|ML_i/N\leq |S|ML/N.
\]
Equality forces support only on directions with $L_i=L$, and every maximal geodesic then has precisely $r$ hits. Apply Lemma~\ref{lem:rigid} to the binary edge weights of $S$, and use the cycle characterization following the lemma. On an even direction each pair of opposite layers contributes one hit and $N/L$ edges; on an odd direction selecting all edges contributes $L$ hits and $N$ edges. These units are disjoint. This proves the size, classification and generating function.

If a tight $r$-cover splits, each of the $r$ disjoint pieces is a single cover, of size at least $N/L$, so each is tight. For $L>1$ every tight single cover must be one opposite pair. Conversely the union of $r$ such pairs splits. When $L=1$, each whole odd direction itself gives one hit, and every tight union splits.
\end{proof}
When $p\geq1$ the numerical bound is attained for every integer $1\leq r\leq(p+q)L$: as $u$ ranges from $0$ to $q$, the intervals $[Lu,Lu+pL]$ cover all these integers. We do not classify non-tight optima when the coefficient vanishes.

\begin{proposition}
If $p\geq1$, then $G$ admits a packing of $N/L$ edge-disjoint maximal geodesics.
\end{proposition}
\begin{proof}
Designate an axis of length $2L$. Take a fixed sequence of $L$ rounds of positive steps, in round $h$ first stepping on the designated axis and then once on each other axis $i$ with $L_i\geq h$, in a fixed order. Start at either $0$ or $L$ on the designated axis and at arbitrary coordinates in every other axis. By Lemma~\ref{lem:projection}, all $N/L$ resulting paths are maximal. The designated steps have distinct edge-index layers as the designated start and round vary. In every other direction the steps likewise have distinct designated layers as these choices vary, since they follow the designated step. For a fixed round, designated start and direction, translation of the other initial coordinates gives distinct edges. Thus no two paths share an edge.
\end{proof}

\section{The two-cover problem on \texorpdfstring{$C_4\cart C_5$}{C4 x C5}}
For clarity, let $H(i,j)$ and $V(i,j)$ be the edges positively changing the first and second coordinates on $C_4\cart C_5$, respectively. In the notation of Theorem~\ref{thm:multi}, $L=2$, $p=q=1$, $N=20$. The only tight single covers are
\[
 A=\{H(i,j): i=0,2\},\qquad B=\{H(i,j): i=1,3\},
\]
where $j$ ranges over all five residues. Both have size ten. The tight double covers are precisely $A\cup B$ and the set of all $V$ edges, both of size twenty. The latter cannot split into two single covers. Thus the minimum total size of two disjoint single covers is twenty, attained only by $A,B$ up to order.

This finite classification was also checked independently. Number edges $H(i,j)$ by $5i+j$ and $V(i,j)$ by $20+5i+j$. The 240 maximal paths are obtained from 20 start vertices, four sign choices, six shuffles of two steps from each direction, and reversal identification. Every edge belongs to 24 of the 240 paths. The following ten-digit hexadecimal masks record the four optima (bit zero at the right).
\[
\begin{array}{lrrrr}
\hline
\text{set}&\text{mask}&\text{size}&\text{hits on each path}\\
\hline
A & \mathtt{0000007c1f}&10&1\\
B & \mathtt{00000f83e0}&10&1\\
A\cup B & \mathtt{00000fffff}&20&2\\
V\text{ direction} & \mathtt{fffff00000}&20&2\\
\hline
\end{array}
\]
An exact rational row reduction of the finite path-incidence matrix gives rank 38; the affine constant-hit equality equations yield these masks upon restricting to binary vectors in $\{0,1\}^{40}$. An independent verifier generated maximal paths by enumerating shortest walks and discarding proper contiguous subpaths of longer ones; it reproduced all 240 paths and the exact classification via a separate integer Gram-determinant check. Independent reproduction also replayed the archived Lean checks of the explicit finite incidence table, packing bound and witnesses, as well as conditional arithmetic lemmas. The interpretation of the table and the general graph theorems are mathematical arguments above, not fully formalized Lean results. Integer-programming replays agreed with the exact optima, but no general bound depends on numerical solver tolerances.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT developed the cylinder and torus arguments, the multiple-cover characterization and exact finite checks. Separate AI-assisted reviewers reproduced the incidence classification and replayed the supporting Lean checks, as described above. AI tools assisted with proof development and manuscript preparation. The source package for this manuscript does not include the computational or Lean files.

\section*{Lean companion}
A scoped Lean 4 companion contains 13 named theorem statements. Periodic arc sums, binary layer characterizations, and conditional two-factor rigidity are covered; the full graph and cylinder theorems are not formalized. The exact public \href{https://github.com/ZackaryLoevseth/q625-cycle-layer-lean/tree/f48baad2ae32099ce3e6b2edf02e39475c2b4b9a}{Lean source} and \href{https://github.com/ZackaryLoevseth/q625-cycle-layer-lean/actions/runs/52151769197}{independent mechanical preflight run} are available. This companion verifies only its stated Lean components, not the entire manuscript.


{\small\begin{thebibliography}{9}
\setlength{\itemsep}{1pt}
\bibitem{edge}
R. Prabha, B. Sandhiya and P. Manuel,
\emph{The Edge Geodesic Transversal Problem},
arXiv:2610.36821v1 (27 October 2026).
\href{https://arxiv.org/abs/2610.36821v1}{arXiv record}.
\bibitem{cylinder}
R. Prabha, B. Sandhiya and P. Manuel,
\emph{Edge Geodesic Transversal of Cylinder and Toroidal Grids},
arXiv:2612.28229v1 (17 December 2026).
\href{https://arxiv.org/abs/2612.28229v1}{arXiv record}.
\bibitem{formal}
Google DeepMind, \emph{formal-papers-2026}: formalization notes for arXiv:2610.36821v1, section on stacked-prism edge geodesic transversals, pinned commit
\texttt{f9d1bd914e884d4f49573abc7aa3f2ba82fec413}.
\href{https://github.com/google-deepmind/formal-papers-2026/blob/f9d1bd914e884d4f49573abc7aa3f2ba82fec413/arxiv/2610.36821/README.md}{Repository notes}.
Prior declarations are reported in the pinned \texttt{StackedPrism.lean} module; the documented results are cited here on the basis of archived primary-source declaration and README excerpts, without claiming a fresh build of that external project.
\bibitem{cuberigidity}
\emph{Extremal geodesic blockers and exponential paired-root stability},
public GN3\_RESEARCH note, pinned commit
\texttt{c9f3f99ea4c752a7ca6be2cb14a67f3602f80169}.
\href{https://github.com/SirCaptainCaleb/GN3_RESEARCH/blob/c9f3f99ea4c752a7ca6be2cb14a67f3602f80169/nori/grand_conjecture/article_xv_projective_face_flag_unification/opposed_projective_face_windows_and_complete_paths/extremal_geodesic_blockers_and_exponential_paired_root_stability.md}{Archived prior-art source}. Cited for the related cube rigidity discussion identified in the frozen source screen; not asserted as a peer-reviewed work.
\end{thebibliography}}
\end{document}